\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,footskip=27pt]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\Li}{\operatorname{Li}_2}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cF}{\mathcal{F}}

\title[False Theta Identities for Nahm-Type Sums]{False Theta Identities for Nahm-Type Sums\\ with a Variable Quadratic Coefficient}
\author{Cetin Hakimoglu-Brown}
\date{December 26, 2026}
\hypersetup{pdftitle={False Theta Identities for Nahm-Type Sums with a Variable Quadratic Coefficient},pdfauthor={Cetin Hakimoglu-Brown}}
\begin{document}

\begin{abstract}
We vary the coefficient $a$ of the first square in a $k$-fold Nahm-type sum studied by Jennings-Shaffer and Milas. We consider the algebra generated by Euler products with eventually periodic integer exponents and unary partial theta series with rational characteristics and periodic complex weights. For every $k\ge 1$, we prove that $a=1$ is the only positive real coefficient for which the sum belongs to this algebra. In particular, this rules out an analogous false theta identity in this class at $a=1/2$. For a broader class of Nahm-type sums, we establish a necessary torsion condition in the Bloch group by proving that the leading radial term on a suitable branch is nonzero at roots of unity of sufficiently large prime order. In our family, this leaves only three positive rational coefficients, $1/2$, $1$ and $2$. We exclude $a=2$ by approaching $q=1$ tangentially and $a=1/2$ by changing the branch of the square root of $q$ at roots of unity of odd prime order.
\end{abstract}
\maketitle

\section{Introduction}
For $k\ge1$ put $N_i=n_i+\cdots+n_k$ and write
$(x)_n=(x;q)_n=\prod_{j=0}^{n-1}(1-xq^j)$. An empty product is $1$, and $(x;q)_\infty$ denotes the corresponding infinite product for $|q|<1$.
Consider the family
\begin{equation}\label{eq:Sk}
 S_{k,a}(q)=\sum_{n_1,\dots,n_k\ge0}
 \frac{q^{aN_1^2+N_2^2+\cdots+N_k^2+N_1+\cdots+N_k}}
 {(q)_{n_k}^2(q)_{n_1}\cdots(q)_{n_{k-1}}}.
\end{equation}
One of the identities in Jennings-Shaffer and Milas \cite[Theorem~1.1]{JSM} is
\begin{equation}\label{eq:BM}
 (q)_\infty S_{k,1}(q)=\sum_{n\in\mathbb Z}\operatorname{sgn}(n)\,q^{(k+1)n^2+kn},
\end{equation}
where $\operatorname{sgn}(0)=1$. In \cite[Section~6.3, (6.12)]{JSM} they observed that a Rogers dilogarithm identity made a similar relation plausible for $a=1/2$. For related identities see \cite{JSM2,KMR}.

We ask how far the coefficient of $N_1^2$ can vary while preserving an identity of this kind. We allow different Euler products in different summands, with no pairing condition on the residue classes and no growth restriction on the individual terms.

Let $\cP$ be the multiplicative group generated by
\[
 q^c,\qquad 1-q^\gamma,\qquad(q^\alpha;q^\beta)_\infty,
 \qquad c\in\mathbb Q,\quad \alpha,\beta,\gamma\in\mathbb Q_{>0}.
\]
All powers of the generators are integral and may have either sign. Equivalently, in a suitable variable $z=q^{1/M_0}$ each member is a monomial times $\prod_{n\ge1}(1-z^n)^{e_n}$ with an eventually periodic sequence of integer exponents. Indeed, each infinite generator contributes one arithmetic progression, and finite factors allow changes at the initial indices.

Let $\cF$ consist of the functions
\begin{equation}\label{eq:F}
 F(q)=q^c\left(\psi_0+\sum_{n\ge1}\psi(n)q^{n^2/M}\right),
 \qquad c\in\mathbb Q,\quad M\in\mathbb Q_{>0},
\end{equation}
where $\psi_0\in\mathbb C$ and $\psi\colon\mathbb Z\to\mathbb C$ is periodic. The constant $\psi_0$ is independent of $\psi(0)$.

Let $\mathcal A$ be the complex algebra generated by $\cP$ and $\cF$. Thus a member of $\mathcal A$ is a finite sum of terms $P F_1\cdots F_s$, with $P\in\cP$, $F_i\in\cF$ and $s\ge0$.
This includes unary theta, partial theta and false theta series of the forms
\[
 \sum_{n\ge0}\chi(n)q^{A(n+b)^2},\qquad
 \sum_{n\in\mathbb Z}\chi(n)q^{A(n+b)^2},\qquad
 \sum_{n\in\mathbb Z}\operatorname{sgn}(n)\chi(n)q^{A(n+b)^2}
\]
for $A\in\mathbb Q_{>0}$, $b\in\mathbb Q$ and periodic complex weights $\chi$. Indeed, split a bilateral sum at zero and translate the starting index of each half-line so that the new shift lies in $[0,1)$. This costs only finitely many monomials. For $b=r/d$ with $0\le r<d$, put $m=dn+r$ and use the periodic weight $\chi((m-r)/d)$ on this residue class and zero elsewhere.

\begin{theorem}\label{thm:main}
For every $k\ge1$ and every real $a>0$, as functions on $0<q<1$,
\[
                    S_{k,a}\in\mathcal A\qquad\Longleftrightarrow\qquad a=1.
\]
\end{theorem}

An irrational $a$ is excluded at once. As $q\to0^+$ we have $S_{k,a}(q)=1+q^{a+1}+o(q^{a+1})$, whereas each member of $\mathcal A$ has a Laurent expansion in some $q^{1/M_0}$, $M_0\in\mathbb Z_{>0}$. Henceforth we take $a$ rational. In any proposed identity we may choose $M_0$ even and divisible by all denominators, including that of $a$. Both sides are holomorphic in $z=q^{1/M_0}$ on $0<|z|<1$ by normal convergence. We may therefore compare them along any path in this punctured disc.

The positivity assumption matters. At $a=0$ and $k=1$ there is the identity
\[
 (q)_\infty^2 S_{1,0}(q)=\sum_{j\ge0}(-1)^j q^{j(j+1)/2}
 =\frac12\sum_{j\in\mathbb Z}\operatorname{sgn}(j)(-1)^j q^{j(j+1)/2}.
\]
Indeed, expanding the infinite product by Euler's formula gives
\[
 (q)_\infty S_{1,0}
 =\sum_{n\ge0}\frac{q^n(q^{n+1};q)_\infty}{(q)_n}
 =\sum_{j\ge0}\frac{(-1)^j q^{j(j+1)/2}}{(q)_j}
                     \sum_{n\ge0}\frac{q^{(j+1)n}}{(q)_n}.
\]
The inner sum equals $(q)_j/(q)_\infty$ and the bilateral identity follows by pairing $j$ with $-j-1$. If $a<0$ the terms with $n_2=\cdots=n_k=0$ already prevent convergence.

\subsection*{Outline of the proof}
The positive real saddle for \eqref{eq:Sk} is governed by a single equation, independent of $k$,
\[
                              1-x=x^a,\qquad 0<x<1 .
\]
If $x$ has a nonreal conjugate, the Bloch--Wigner dilogarithm detects it. To use this fact we determine the leading term at roots of unity of prime order, prove that the finite sum in its coefficient is nonzero, and apply the cyclic dilogarithm regulator of Calegari, Garoufalidis and Zagier \cite{CGZ}. This approach uses the connection between radial asymptotics and cyclic dilogarithms developed in \cite{GZ}. Sections~\ref{sec:lateral} and \ref{sec:compare} explain why cancellation among terms on the proposed product side does not remove the obstruction.

Only $1/2$, $1$ and $2$ give totally real $x$. A Bailey pair treats the three cases differently. For $a=1$ it gives \eqref{eq:BM} directly. For $a=2$ it reduces the question to a two-dimensional sum whose largest terms reinforce each other along a tangential approach to $1$. For $a=1/2$ we approach roots of unity of odd prime order $p$ with $q^{1/2}\to e^{\pi i/p}$. Two oscillatory terms then arise from the sixth roots of unity. Their first Gaussian integrals cancel in the outer summation. We prove the nonvanishing of the remaining coefficients by a matrix calculation modulo $1-\zeta_p$.

\section{A Bailey pair and the coefficients one and two}\label{sec:two}
\subsection{Reduction to two variables}
For $a>0$ we have
\begin{equation}\label{eq:bailey}
 S_{k,a}(q)=\sum_{r\ge0}q^{kr(r+1)-r}(1-q^{2r+1})
 \sum_{n\ge r}\frac{q^{an^2+n}}{(q)_{n-r}(q)_{n+r+1}}.
\end{equation}
Here the number of summation variables on the right is independent of $k$. To see this, fix $N_1=N$ in \eqref{eq:Sk} and remove $q^{aN^2+N}$. The remaining sum is obtained by iterating $k-1$ times the operator
\[
 (\mathcal B f)_N=\sum_{m=0}^N\frac{q^{m(m+1)}}{(q)_{N-m}}f_m
\]
on $f_N=1/(q)_N^2$. The initial expansion, equivalent to the Bailey pair in \cite[(2.4)]{JSM} at parameter $q$, is
\[
 \frac{1}{(q)_N^2}=\sum_{r=0}^N q^{r^2}(1-q^{2r+1})g_r(N),
 \qquad g_r(N)=\frac{1}{(q)_{N-r}(q)_{N+r+1}},
\]
where $g_r(N)=0$ for $N<r$. Indeed the summand is the difference of consecutive terms of $q^{r^2}/((q)_{N-r}(q)_{N+r})$, with the last term at $r=N+1$ set to zero. Also $\mathcal B g_r=q^{r(r+1)}g_r$, by
\[
 \sum_{j=0}^m\frac{q^{j(j+b)}}{(q)_{m-j}(q)_j(q)_{j+b}}
   =\frac1{(q)_m(q)_{m+b}},\qquad m=N-r,\quad b=2r+1.
\]
For the last identity, classify partitions with at most $m$ rows according to the largest rectangle of height $j$ and width $j+b$ that fits in their diagram. To the right there are at most $j$ rows, and below is a partition in an $(m-j)$ by $(j+b)$ box. Its Gaussian binomial generating function is $(q)_{m+b}/((q)_{m-j}(q)_{j+b})$. Dividing by $(q)_{m+b}$ proves the identity. Iteration and absolute convergence now give \eqref{eq:bailey}.

For $a=1$, set $n=r+j$ in the inner sum of \eqref{eq:bailey}. Letting $m\to\infty$ in the rectangle identity with $b=2r+1$ shows that this sum equals $q^{r(r+1)}/(q)_\infty$. The two terms in $1-q^{2r+1}$ give the indices $r$ and $-r-1$ in \eqref{eq:BM}.

\subsection{A tangential approach to one}

For the coefficient $2$ we let the order of the root of unity tend to infinity.
The absolute values of the summands in \eqref{eq:bailey} are concentrated
near a point where their successive phases agree to first order.

\begin{proposition}\label{prop:two}
Let $P$ tend to infinity through multiples of six, and put
\[
 c=(\log P)^2,\qquad \tau=\frac{c}{P^2}-\frac{2\pi i}{P},
 \qquad q=e^{-\tau},\qquad q^\alpha=e^{-\alpha\tau}.
\]
For every $k\ge1$ we have
\[
 \lim_{P\to\infty}\frac1P\log|S_{k,2}(q)|
 =-2\int_0^{1/6}\log(2\sin\pi x)\,dx>0.
\]
Every $G\in\mathcal A$ satisfies $|G(q)|\le\exp(o(P))$.
\end{proposition}

\begin{proof}
We first bound the functions in $\mathcal A$. The series in \eqref{eq:F}
are $O(P/\sqrt c)$ by comparison with a Gaussian integral.
The monomials and finite factors in $\cP$, including their inverses,
are at most polynomial in $P$. For $\alpha,\beta>0$ we have
\[
 \log|(q^\alpha;q^\beta)_\infty|
 =-\Re\sum_{\ell\ge1}\frac{e^{-\alpha\ell\tau}}{\ell(1-e^{-\beta\ell\tau})}.
\]
For $\ell\le P/(2\beta)$ the quotient before division by $\ell$ is
$1/(\beta\ell\tau)+O(1)$ uniformly, by removing the pole at zero.
Since $\Re(1/\tau)\le c/(4\pi^2)$, this part contributes $O(c+\log P)$.
The rest is bounded in absolute value by
\[
 \sum_{\ell>P/(2\beta)}
 \frac{e^{-\alpha c\ell/P^2}}{\ell}
 \left(1+\frac{P^2}{\beta c\ell}\right)
 =O(\log P+P/c)=o(P).
\]
This proves the asserted bound for all finite sums and products.

Put $N=P/6$, $\zeta=e^{2\pi i/P}$ and
$F_s=\prod_{j=1}^s|1-\zeta^j|$ for $0\le s<P$.
We will use
\begin{equation}\label{eq:tangent-min}
 \frac{\log F_N}{P}\longrightarrow \int_0^{1/6}\log(2\sin\pi x)\,dx<0,
 \qquad
 F_s\gg F_N\exp\bigl(b(s-N)^2/P\bigr)
\end{equation}
for some $b>0$. The first assertion follows by subtracting $\log x$
from the integrand and using Stirling's formula. For $|s-N|\le P/12$
the second follows by summing $\log(2\sin(\pi j/P))$, since the
function $x\mapsto\log(2\sin\pi x)$ vanishes at $1/6$ and its
derivative is bounded below by a positive constant on $[1/12,1/4]$.
Outside this interval use the monotonicity of $F_s$ on the three
ranges separated by $N$ and $5N$, together with $F_{P-1}=P$,
decreasing $b$ if necessary.

For any $m=LP+s$ with $L\ge0$ and $0\le s<P$,
\begin{equation}\label{eq:tangent-block}
 |(q)_m|\ge e^{-cm(m+1)/(4P^2)}c^L L!\,F_s .
\end{equation}
Indeed,
\[
 |1-q^j|=e^{-cj/(2P^2)}
 \left(4\sin^2(\pi j/P)+4\sinh^2(cj/(2P^2))\right)^{1/2}.
\]
Use the sine term for $P\nmid j$ and the bound $c\ell/P$ for
the square root at $j=\ell P$. Each complete block then contributes
$P\cdot c\ell/P$ apart from the exponential.
For $1\le j\le N$ the ratio of the hyperbolic sine to the sine is
$O(c/P)$, so \eqref{eq:tangent-block} at $m=N$ is sharp up to a
factor $1+O(c^2/P)$. In particular, setting $A=q^{2N^2+N}/(q)_N^2$ gives
\[
 |A|=F_N^{-2}e^{-c/24}(1+o(1)).
\]

By \eqref{eq:bailey}, $S_{k,2}(q)$ is the sum over $0\le r\le n$ of
\[
 T(n,r)=\frac{q^{2n^2+n+kr(r+1)-r}(1-q^{2r+1})}
 {(q)_{n-r}(q)_{n+r+1}} .
\]
Write $s_-,s_+$ for the residues of $n-r,n+r+1$ in $[0,P-1]$.
By \eqref{eq:tangent-block},
\[
 |T(n,r)|\le\frac{2}{F_{s_-}F_{s_+}}
 \exp\!\left(-\frac c{P^2}
 \left(\frac32n^2+(k-\tfrac12)r^2+(k-\tfrac32)r-\tfrac12\right)\right).
\]
The two terms involving $r$ have nonnegative sum for integral $r\ge0$. For $n\ge P/2$,
use $3n^2/2\ge n^2/2+P^2/4$ and \eqref{eq:tangent-min}. These terms
contribute $O(P^2F_N^{-2}e^{-c/4})=o(\sqrt P\,|A|)$ in absolute value.
For $n<P/2$ there is no reduction modulo $P$ in $s_\pm$. Write
$m=n-N$ and $W=\sqrt P(\log P)^2$. Since
\[
 (s_--N)^2+(s_+-N)^2=2(m+1/2)^2+2(r+1/2)^2,
\]
the terms with $|m|>W$ or $r>W$ contribute
$O(P^2F_N^{-2}e^{-bW^2/P})=o(\sqrt P\,|A|)$.

It remains to sum over $|m|\le W$, $0\le r\le W$. Put
$Q=e^{i\pi/3}$ and note that $Q/(1-Q)=Q^2$.
For $|j|\le 2W+1$, Taylor expansion gives
\[
 \log(1-q^{N+j})=\log(1-Q)-\frac{2\pi i Q^2 j}{P}
             +O\left(\frac cP+\frac{j^2}{P^2}\right).
\]
Summing forwards or backwards gives, uniformly for $|y|\le 2W+1$,
\[
 \frac{(q)_{N+y}}{(q)_N}
 =(1-Q)^y\exp\!\left(-\frac{\pi i Q^2}{P}y(y+1)\right)(1+o(1)),
\]
since $Wc/P+W^3/P^2=o(1)$. Apply this with $y=m-r,m+r+1$.
The factor $Q^{4m}$ from $q^{4Nm}$ cancels $(1-Q)^{2m}$.
Also $1-q^{2r+1}=-(2\pi i/P)(2r+1)(1+o(1))$. Thus
\[
 \frac{T(N+m,r)}{A}
 =-\frac{2\pi i(2r+1)}{P(1-Q)}
  \exp\!\left(\frac{2\pi i}{P}
  \bigl((2+Q^2)m^2+(k+Q^2)r^2\bigr)\right)(1+o(1)).
\]
The error is uniform. Since $\Im(Q^2)>0$, the absolute values of the
main terms sum to $O(\sqrt P)$. The two Gaussian Riemann sums yield
\[
 \begin{aligned}
 \lim_{P\to\infty}\frac{S_{k,2}(q)}{\sqrt P\,A}
 &=-\frac{2\pi i}{1-Q}
 \int_{\mathbb R}e^{2\pi i(2+Q^2)x^2}\,dx
 \int_0^\infty 2u e^{2\pi i(k+Q^2)u^2}\,du\\
 &=\frac{1}{(1-Q)(k+Q^2)\sqrt{-2i(2+Q^2)}}\ne0 ,
 \end{aligned}
\]
where the square root has positive real part.
The estimate for $|A|$ and \eqref{eq:tangent-min} now give the limit.
\end{proof}

\section{An arithmetic test for radial coefficients}\label{sec:arith}

We give the form of the cyclic dilogarithm obstruction used below. Write $\zeta_m=e^{2\pi i/m}$, let $p$ be a large prime and set $\zeta=\zeta_p$. For a fixed power of two $d$, possibly $1$, put $L_p=\mathbb Q(\zeta_{dp})$. We compare the fields generated by two types of radicals. The Euler products contribute $p$th roots of elements of $L_p$. The saddle contributes a $p$th root built from a Bloch group element over a fixed number field.

Let $F$ be a finite Galois extension of $\mathbb Q$ with $F\cap\mathbb Q(\zeta_d)=\mathbb Q$. For all sufficiently large $p$ we have $F\cap L_p=\mathbb Q$. Indeed $p$ is unramified in $F(\zeta_d)$ and totally ramified in $\mathbb Q(\zeta_p)$. Define
\[
 D_\zeta(w)=\prod_{j=1}^{p-1}(1-\zeta^j w)^j,\qquad
 \mathcal H_p=F(\zeta)\bigl(y^{1/p}:y\in F^\times\bigr),\qquad
 T_p=\mathcal H_p L_p\bigl(y^{1/p}:y\in L_p^\times\bigr).
\]
Only finitely many generators enter any field calculation. Here and below, adjoining a $p$th root requires no choice of branch for the field, since it already contains $\zeta$.

Write $B(F)$ for the Bloch group of $F$ and $[X]$ for the formal symbol associated to $X\in F\setminus\{0,1\}$. Given a representative $\sum_i m_i[X_i]$ of $\xi\in B(F)$, choose $u_i^p=X_i$ and put
\begin{equation}\label{eq:cyclic}
 P_\zeta(\xi)=\prod_i\left(\frac{D_\zeta(u_i)}{D_\zeta(1)}\right)^{m_i},
 \qquad u_i^p=X_i .
\end{equation}
The product in \eqref{eq:cyclic} uses these choices. The invariant used below is its class modulo $p$th powers in $\mathcal H_p$. We follow \cite{CGZ}, with the boundary of $[X]$ given by $X\wedge(1-X)$ up to an overall sign. Multiplication by $2$ removes any ambiguity between the exterior square and the antisymmetric tensor quotient.

\begin{lemma}\label{lem:Kummer}
Suppose $\sigma\in\operatorname{Gal}(F/\mathbb Q)$ and $\sigma\xi-\xi$ has infinite order in $B(F)$. Then for all sufficiently large primes $p$,
\[
              [T_p(P_\zeta(\xi)^{1/p}):T_p]=p.
\]
\end{lemma}

\begin{proof}
By Calegari, Garoufalidis and Zagier \cite[Theorem~1.2 and Section~2.3]{CGZ}, the class of \eqref{eq:cyclic} in
$\mathcal H_p^\times/\mathcal H_p^{\times p}$ depends only on the class of $\xi$ in $B(F)/pB(F)$ and the resulting map is injective for all sufficiently large $p$. To recall the last point, their regulator $R_\zeta$ is an injective lift of this map to the inverse cyclotomic character space in $F(\zeta)^\times/F(\zeta)^{\times p}$. The kernel on passing to $\mathcal H_p$ is spanned by classes from $F^\times$, on which the cyclotomic Galois group acts trivially. These two character spaces have zero intersection for large $p$.

The group $B(F)$ is finitely generated, so $\sigma\xi-\xi$ is nonzero modulo $p$ for all sufficiently large $p$. Extend $\sigma$ to fix $L_p$. It preserves $\mathcal H_p$, and \eqref{eq:cyclic} shows that it moves the class of $P_\zeta(\xi)$ in $\mathcal H_p^\times/\mathcal H_p^{\times p}$. Passage to $\mathcal H_p L_p$ preserves this inequality by the norm map, since the degree divides $[\mathbb Q(\zeta_d):\mathbb Q]$.

Finally, adjoining the $p$th roots of elements of $L_p$ kills only the span of their classes, all fixed by $\sigma$. Indeed, over a field containing $\zeta$, if $v^p$ is in the base field and $v$ belongs to an extension generated by finitely many such roots, the character $g\mapsto g(v)/v$ is a product of characters of the generators. Those characters separate points of the elementary abelian Galois group. Dividing $v$ by the corresponding monomial gives an element of the base field. This proves the assertion for every finite list and hence for their union.
\end{proof}

We shall also use the following observation to deal with arbitrary complex weights. Suppose that $U_p$ is algebraic of degree $p$ over $T_p$ and $E_p/T_p$ is finite of degree prime to $p$. For any fixed finite set $\mathcal C\subset\mathbb C$,
\begin{equation}\label{eq:fixed}
             U_p\notin\operatorname{span}_{E_p}\mathcal C
             \qquad\text{for all sufficiently large }p .
\end{equation}
Indeed, take a single $\overline{\mathbb Q}$-linear map from the $\overline{\mathbb Q}$-span of $1$ and $\mathcal C$ to $\overline{\mathbb Q}$ fixing $1$. It fixes every algebraic number. If the inclusion held, applying this map would put $U_p$ in $E_p E$, where $E$ is the fixed number field generated by the images of $\mathcal C$. For $p>[E:\mathbb Q]$ the degree $[E_p E:T_p]$ is prime to $p$, a contradiction.

\section{Exact expansions at roots of unity}\label{sec:lateral}

For partial theta series compare the exact decompositions of \cite{HLSS}. We use a common ray above the positive real axis for the products and the theta
series. Moving the integration paths to this ray separates off explicit
exponentially small terms. In what remains, a zero asymptotic expansion implies
exact vanishing.

In this section and the next, $\mathcal E(v)=\exp(2\pi i v)$ denotes the Fourier phase. We use the principal branch of the dilogarithm $\Li(z)$, defined for $|z|<1$ by $\sum_{n\ge1}z^n/n^2$ and continued to $\mathbb C\setminus[1,\infty)$, with $\Li(1)=\pi^2/6$.

\subsection{Laplace integrals and cancellation}
Fix $0<\theta<\pi/2$ and write $\int_\theta$ for integration from zero to
$e^{i\theta}\infty$. Let $\mathcal L$ consist of functions of small positive $t$ of the form
\[
 f(t)=c+\int_\theta e^{-u/t}H(u)\,du ,
\]
where $H$ is holomorphic on a disc about zero together with an open sector
about the ray and satisfies $|H(u)|\le C e^{B|u|}$ there. The disc and sector
may be shrunk. If the Taylor expansion at zero is
\[
 H(u)=\sum_{j=0}^{\infty}h_j\,u^j,
\]
then, as $t\to0^+$,
\begin{equation}\label{eq:lateral-watson}
 \begin{aligned}
 f(t)&\sim c+\sum_{j=0}^{\infty} j!\,h_j\,t^{j+1} \\[4pt]
     &= c+h_0\,t+h_1\,t^2+2h_2\,t^3+6h_3\,t^4+\cdots .
 \end{aligned}
\end{equation}
Indeed, integrate a Taylor polynomial, bounding the local remainder by the
next power of $|u|$ and the rest by an exponentially small quantity.
Thus a zero expansion forces $c=0$ and $H=0$ by analytic continuation.

The class contains all convergent power series by \eqref{eq:lateral-watson}
and termwise integration of their entire kernels. It is stable under positive
rescaling of $t$, addition, multiplication and exponentiation. For the last
two claims, products of integrals correspond by Fubini to convolution
$(H*K)(u)=\int_0^u H(v)K(u-v)\,dv$ along a segment. The $j$-fold convolution
of $H$ is bounded by $C^j e^{B|u|}|u|^{j-1}/(j-1)!$ for $j\ge1$.
Thus the exponential series of an integral has a normally convergent kernel
of at most exponential growth, and termwise integration is justified for
small $t$. In particular,
\begin{equation}\label{eq:lateral-flat}
 \sum_{j=1}^m t^{r_j}f_j(t)=O(t^n)\text{ for every }n
 \quad\Longrightarrow\quad
 \sum_{j=1}^m t^{r_j}f_j(t)=0\quad(0<t\ll1)
\end{equation}
for $r_j\in\mathbb Q$ and $f_j\in\mathcal L$. Group exponents modulo $\mathbb Z$
and factor out the least power in each group. The remaining functions are in
$\mathcal L$, and the groups have disjoint sets of powers.

\subsection{Infinite products}
Let $0<x\le1$ and $0\le\varphi<1$ be rational. Set $\varphi_- = 1-\varphi$ and take $\varphi_+=\varphi$ if $\varphi>0$,
with $\varphi_+=1$ if $\varphi=0$. For $y>0$ put $Y=\exp(-4\pi^2/y)$ and
\[
 C_{\varphi,x}(y)=
 \begin{cases}
 (1-\mathcal E(\varphi))^{1/2-x},&\varphi>0,\\
 \sqrt{2\pi}\,y^{1/2-x}/\Gamma(x),&\varphi=0 ,
 \end{cases}
\]
using the principal logarithm. We claim the exact identity
\begin{equation}\label{eq:lateral-product}
 \begin{aligned}
 (\mathcal E(\varphi)e^{-xy};e^{-y})_\infty
 &= C_{\varphi,x}(y)\exp\!\left(-\frac{\Li(\mathcal E(\varphi))}{y}+J_{\varphi,x}(y)\right)\\
 &\qquad{}\times (\mathcal E(-x)Y^{\varphi_+};Y)_\infty ,
 \end{aligned}
\end{equation}
where $J_{\varphi,x}\in\mathcal L$ has zero constant term and expansion
\begin{equation}\label{eq:lateral-coeff}
 J_{\varphi,x}(y)\sim\sum_{j\ge1}
 \frac{(-1)^{j+1}}{j!}\zeta(-j,x)\operatorname{Li}_{1-j}(\mathcal E(\varphi))\,y^j .
\end{equation}
Here $\zeta(s,x)$ is the Hurwitz zeta function and
$\operatorname{Li}_s(1)$ means $\zeta(s)$ by continuation. These coefficients
belong to $\mathbb Q(\mathcal E(\varphi))$ by the Bernoulli polynomial formula and the
rational expressions for polylogarithms of nonpositive integral order.

For the proof, denote integration on an upward vertical line of real part $b$
by $\int_{(b)}$. Expanding the logarithms of the
factors and using Mellin inversion gives their sum as
\[
 -\int_{(2)}\Gamma(s)\operatorname{Li}_{s+1}(\mathcal E(\varphi))\zeta(s,x)y^{-s}
 \,\frac{ds}{2\pi i}.
\]
Shift to $\Re s=-d$ with $1<d<2$. The residues at $1,0,-1$ give
$-\Li(\mathcal E(\varphi))/y$, $\log C_{\varphi,x}(y)$ and the linear term in
\eqref{eq:lateral-coeff}, respectively. For $\varphi=0$ use
$\zeta'(0,x)=\log(\Gamma(x)/\sqrt{2\pi})$ and
$\Gamma(s)\zeta(1+s)=s^{-2}+O(1)$ at zero.
Shifting farther left gives the remaining coefficients. The shifts follow
from Stirling's estimate and polynomial bounds in vertical strips for
Hurwitz zeta functions, since for rational $\varphi$ the periodic Dirichlet
series is a finite combination of such functions times a scale factor.

Put $u=-s$, $A_\pm=\zeta(u,\varphi_\pm)$ and
$B_\pm=\operatorname{Li}_{1+u}(\mathcal E(\pm x))$. The Hurwitz functional equations give
\[
\begin{aligned}
 \operatorname{Li}_{1-u}(\mathcal E(\varphi))
 &=\frac{\Gamma(u)}{(2\pi)^u}
 (e^{i\pi u/2}A_++e^{-i\pi u/2}A_-),\\
 \zeta(-u,x)&=\frac{i\Gamma(1+u)}{(2\pi)^{1+u}}
 (-e^{-i\pi u/2}B_++e^{i\pi u/2}B_-).
\end{aligned}
\]
Using reflection, the remaining integral is
\[
 \int_{(d)}\Gamma(u)\left(\frac{y}{4\pi^2}\right)^u
 \frac{i\bigl(-A_+B_++A_-B_-+e^{i\pi u}A_+B_--e^{-i\pi u}A_-B_+\bigr)}
 {2\sin\pi u}\,\frac{du}{2\pi i}.
\]
Replace $e^{i\pi u}$ by $e^{-i\pi u}+2i\sin\pi u$. The extra summand from
$2i\sin\pi u$ gives, by the absolutely convergent Dirichlet series and
Mellin inversion,
\[
 -\sum_{n\ge0,\ m\ge1}\frac{\mathcal E(-mx)}m Y^{m(n+\varphi_+)}
 =\log(\mathcal E(-x)Y^{\varphi_+};Y)_\infty .
\]

To see that the rest belongs to $\mathcal L$, put $K(z)=-z^2/(1+z)$.
For $\tau>0$ and $\epsilon=0,1$ we have
\[
 \int_{(d)}\Gamma(u)(y/\tau)^u e^{-i\pi\epsilon u}
 \frac{\pi}{\sin\pi u}\,\frac{du}{2\pi i}
 =\int_\theta e^{-\xi/y} K((-1)^\epsilon\xi/\tau)\,\frac{d\xi}{\xi}.
\]
Indeed, the inverse Mellin integral of $\pi z^u/\sin\pi u$ on this line
is $K(z)$ by the beta integral, with $\arg z=\theta-\pi\epsilon$.
Insert it on the right and integrate $\xi^{u-1}$ against the exponential.
Absolute convergence follows from $|\arg z|<\pi$ and $\cos\theta>0$.
Apply this formula termwise with $\tau=4\pi^2 m(n+\varphi_\pm)$.
On a sector about the ray, $|K(\pm\xi/\tau)|\le C|\xi/\tau|^2$, also valid on a
common small disc. Since $\sum_{n\ge0,m\ge1}1/(m\tau^2)<\infty$, the resulting
kernels, including the factor $1/\xi$, sum normally and grow at most linearly.
This proves \eqref{eq:lateral-product} after including the linear residue
in $J_{\varphi,x}$.

\subsection{Periodic partial theta series}
Let $\psi$ have period $N$, $\widehat\psi(m)=N^{-1}\sum_{j=1}^N\psi(j)\mathcal E(-jm/N)$
and $M>0$ be rational. Then
\begin{equation}\label{eq:lateral-theta}
 \sum_{n\ge1}\psi(n)e^{-n^2t/M}
 =V_\psi(t)+\sqrt{\frac{\pi M}{t}}\left(
 \frac{\widehat\psi(0)}2+
 \sum_{m\ge1}\widehat\psi(m)e^{-\pi^2 M m^2/(N^2t)}\right),
\end{equation}
where $V_\psi\in\mathcal L$ has expansion coefficients that are rational linear combinations of the values of $\psi$.
For an even weight, Poisson summation on residue classes gives this with
$V_\psi=-\psi(0)/2$. By linearity it remains to treat odd $\psi$.
In that case
\[
 G(z)=\frac{\sum_{j=1}^N\psi(j)e^{-jz}}{1-e^{-Nz}}
\]
is even and regular at zero. On $\Re z>0$ this is the generating series
$\sum_{n\ge1}\psi(n)e^{-nz}$. Thus Gaussian Fourier inversion gives the
left side of \eqref{eq:lateral-theta} as
\[
 \frac{1}{\sqrt{4\pi t}}\int_{\mathbb R+i\delta}
 e^{-z^2/(4t)}G(-iz/\sqrt M)\,dz,\qquad \delta>0 .
\]
The series converges absolutely there and the individual Gaussian integrals
may be shifted to the real axis. Rotate the path to $e^{i\theta/2}\mathbb R$,
oriented from left to right. The crossed poles are at
$z=-2\pi m\sqrt M/N$ for $m\ge1$, with residues $i\sqrt M\,\widehat\psi(m)$
for the $G$ factor. The original integral equals the rotated integral minus
$2\pi i$ times the residues, giving the exponential series in
\eqref{eq:lateral-theta}. To justify the deformation, truncate at vertical
lines midway between consecutive possible poles. The quotient is bounded
there by periodicity and evenness, and the Gaussian decays uniformly on
the joining segments since $\theta/2<\pi/4$.

By evenness and $u=z^2/4$, the rotated integral including its prefactor is
\[
 V_\psi(t)=\frac1{\sqrt{\pi t}}\int_\theta e^{-u/t}u^{-1/2}H(u)\,du,
 \qquad H(u)=G(-2i\sqrt{u/M}).
\]
Here $H$ is regular at zero, bounded in a sector about the ray, and its
Taylor coefficients lie in the $\mathbb Q$-span of the values of $\psi$. Termwise asymptotic
integration multiplies them by $\Gamma(j+1/2)/\sqrt\pi\in\mathbb Q$.
Finally put $\widetilde H(u)=\pi^{-1}\int_0^1 H(vu)\,dv/\sqrt{v(1-v)}$.
Convolving $u^{-1/2}H(u)$ with $u^{-1/2}$ gives
$V_\psi(t)=t^{-1}\int_\theta e^{-u/t}\widetilde H(u)\,du$.
Integration by parts gives $V_\psi(t)=\widetilde H(0)+\int_\theta e^{-u/t}\widetilde H'(u)\,du$,
and Cauchy's estimate bounds $\widetilde H'$ on a smaller sector. Hence $V_\psi\in\mathcal L$.

\section{What the product side can contribute}\label{sec:compare}

Fix an expression in $\mathcal A$ and an even common denominator $M_0$ as in the introduction. We use $z=q^{1/M_0}$ as the variable, so $q^b=z^{M_0 b}$ whenever $M_0 b\in\mathbb Z$. Let $d_2$ be the largest power of two dividing $M_0$. For a prime $p\nmid M_0$, choose $v$ with $vM_0\equiv1\pmod p$. For $d=1$ or $d=d_2$ approach the boundary by
\begin{equation}\label{eq:cusp}
 z=\omega e^{-t/M_0},\qquad \omega=\zeta_d\zeta_p^v,\qquad t\to0^+ .
\end{equation}
Both paths give $q=\zeta e^{-t}$ with $\zeta=\zeta_p$. For $d=1$ we write $q^b=\zeta^b e^{-bt}$, where the exponent $b=m/n$ of $\zeta$ means $mn^{-1}$ in $\mathbb F_p$. The paths give opposite square roots of $q$. With $h=e^{\pi i/p}$ we have
\[
 e^{t/2}q^{1/2}=\omega^{M_0/2}=
 \begin{cases}
 \zeta^{(p+1)/2}=-h,&d=1,\\
 h,&d=d_2.
 \end{cases}
\]
Indeed $M_0/d_2$ is odd, so the second choice introduces the factor $\zeta_{d_2}^{M_0/2}=-1$. Section~\ref{sec:positive} uses the first path and Section~\ref{sec:ct} the second.

\begin{proposition}\label{prop:rhs}
Let $B_p(t)$ be the proposed expression in $\mathcal A$ evaluated along \eqref{eq:cusp}. Suppose for each sufficiently large $p$ we have
\[
 e^{-\beta_p/t} B_p(t)=t^\mu\sum_{j=1}^{r_p} c_{p,j} e^{i\nu_{p,j}/t}+o(t^\mu),
\]
with $\mu\in\mathbb Q$, $\beta_p$ real and the real frequencies $\nu_{p,j}$ distinct. There is a finite set $\mathcal C\subset\mathbb C$ independent of $p$ such that every $c_{p,j}$ belongs to $\operatorname{span}_{E_p}\mathcal C$ for some finite extension $E_p/T_p$ of degree prime to $p$. Here $F$ in the definition of $T_p$ may be any fixed field as in Section~\ref{sec:arith}.
\end{proposition}

\begin{proof}
We first track the constants in Section~\ref{sec:lateral}. Consider one generator $(z^A;z^B)_\infty$, reducing to $1\le A\le B$ by finite factors. Splitting into residue classes modulo $dp$ gives factors of \eqref{eq:lateral-product} with
\begin{equation}\label{eq:split}
 \mathcal E(\varphi)=\omega^{A+Bj},\qquad x=\frac{A+Bj}{Bdp},\qquad
 y=\frac{Bdp}{M_0}t,\qquad 0\le j<dp.
\end{equation}
If $\mathcal E(\varphi)\ne1$, put $c=(1-\mathcal E(\varphi))^{1/2-x}$. Then $c^{2Bdp}\in L_p^\times$. Hence $c^{2Bd}\in T_p$ by definition. Adjoining the $2Bd$th roots of unity and then the $c$ themselves requires only steps of degree bounded independently of $p$. Although the number of steps can grow with $p$, their degrees are all prime to $p$ for $p$ sufficiently large.

If $\mathcal E(\varphi)=1$, then $dp\mid A+Bj$, so $x$ belongs to the fixed list $1/B,\ldots,B/B$. There are at most $B$ such indices. The power $(Bdp/M_0)^{1/2-x}$ again needs only roots of bounded order. Thus the only remaining constants here are drawn from the fixed finite list $\sqrt{2\pi}/\Gamma(x)$. For every phase the coefficients in \eqref{eq:lateral-coeff} are in $L_p$. The infinite product in $Y$ in \eqref{eq:lateral-product} introduces roots of unity of order dividing $Bdp$, already available after a bounded cyclotomic extension. Finite factors and their inverses give convergent Laurent series in $t$ over $L_p$.

For the theta terms, the phase in $z^{M_0n^2/M}$ changes the periodic weights by roots of unity in $L_p$. If the original period is $N$, a period of the new weights is $Ndp$. The Fourier coefficients in \eqref{eq:lateral-theta} are therefore linear combinations of the original weights over a cyclotomic extension of bounded relative degree. The additional factor is $\sqrt{\pi M}$. Shifts $q^c$ give a root of unity in $L_p$ times $e^{-ct}$. All these extensions may be taken together to form $E_p$, adjoining the requisite roots of unity first. Products of the fixed complex constants occur with bounded multiplicities, allowing reciprocal gamma factors as well. The scalar coefficients of the given finite sum are fixed as well. This gives a finite set $\mathcal C$ without any independence assumption about gamma values.

For completeness we verify that cancellations cannot introduce any other constants. At fixed $p$ all exponential corrections in \eqref{eq:lateral-product} and \eqref{eq:lateral-theta} are convergent power series in a common $X=e^{-\delta/t}$, with $\delta$ a positive rational multiple of $\pi^2$. The product corrections have constant term one and may be inverted. The rational powers $t^r$ from \eqref{eq:lateral-product} are kept separate from the Laplace integrals. Thus $e^{-\beta_p/t}B_p(t)$ is a finite sum of terms
\[
 e^{\lambda/t}t^r f(t)U(X),\qquad
 \lambda\in\mathbb C,\quad r\in\mathbb Q,\quad f\in\mathcal L,
\]
with $U$ holomorphic at zero. The constants already listed suffice for the coefficients obtained by expanding each term. Truncate $U$ through all indices $n$ with $\Re\lambda-n\delta\ge0$. The total error is $O(e^{-\epsilon/t})$ for some $\epsilon>0$, since $f$ is bounded. Collect like complex exponents, so the coefficient of each $e^{\lambda/t}$ is a finite sum of $t^r f(t)$.

At the largest positive real part, any nonzero coefficient has a first power of $t$ by \eqref{eq:lateral-flat}. Divide out the common real exponential and the smallest such power. The assumed bound on $e^{-\beta_p/t} B_p(t)$ would imply that a nonzero finite sum $\sum b_j e^{i\nu_j/t}$ with distinct real frequencies tends to zero. This is impossible by averaging its squared modulus in $1/t$ over $[R,2R]$ as $R\to\infty$. Hence every coefficient at this real part vanishes identically. Repetition removes all positive real parts. At real part zero the same argument eliminates powers below $\mu$ and identifies the coefficients at $\mu$ frequency by frequency. These belong to the specified span.
\end{proof}

\section{The obstruction at the positive saddle}\label{sec:positive}

We prove a necessary condition that applies to a larger class of sums. Let $C$ be a positive definite symmetric rational $k\times k$ matrix, $b\in\mathbb Q^k$ and $r_1,\ldots,r_k$ positive integers. Vectors are columns, and $v^{\mathsf T}$ denotes the transpose of $v$. Set
\begin{equation}\label{eq:weighted}
 \mathcal N(q)=\sum_{n\in\mathbb Z_{\ge0}^k}
 \frac{q^{f(n)}}{\prod_i(q)_{n_i}^{r_i}},
 \qquad f(n)=\tfrac12 n^{\mathsf T}Cn+b^{\mathsf T}n,\qquad R=\sum_i r_i .
\end{equation}
The saddle equations have a unique solution $X$ in $(0,1)^k$,
\begin{equation}\label{eq:saddle}
               (1-X_i)^{r_i}=\prod_j X_j^{C_{ij}}.
\end{equation}
Indeed, the function
\[
 \mathcal V(y)=\sum_i r_i\bigl(\pi^2/6-\Li(e^{-y_i})\bigr)-\tfrac12 y^{\mathsf T}Cy
\]
attains its maximum on the nonnegative orthant. It tends to $-\infty$ at infinity, and the inward derivative in a vanishing coordinate is $+\infty$. At an interior maximum $y^*$ the gradient equations give \eqref{eq:saddle} with $X_i=e^{-y_i^*}$. Strict concavity gives uniqueness, since
\[
 -\mathcal V''(y)=C+\operatorname{diag}\left(\frac{r_i e^{-y_i}}{1-e^{-y_i}}\right).
\]
Put $H=-\mathcal V''(y^*)$ and $\Lambda=\mathcal V(y^*)$. Clearing denominators in \eqref{eq:saddle} gives polynomial equations over $\mathbb Q$ with nonsingular Jacobian at $X$, as the logarithmic Jacobian before clearing is $-H$. The solution is therefore isolated and algebraic.

\smallskip
\noindent We write $\operatorname{BW}$ for the \emph{Bloch--Wigner dilogarithm}. For nonreal $z$ it is given by
\[
 \operatorname{BW}(z)=\Im\bigl(\Li(z)\bigr)+\log|z|\,\arg(1-z),
 \qquad -\pi<\arg(1-z)<\pi .
\]
It extends continuously by $\operatorname{BW}(x)=0$ for real $x$. Off the real axis it has the sign of $\Im z$ \cite{Zag}. Thus $\operatorname{BW}(z)=0$ exactly when $z$ is real.

\begin{theorem}\label{thm:positive}
If $\mathcal N\in\mathcal A$ and $D_C$ is a positive common denominator of the entries of $C$, then
\[
                 \xi=2D_C\sum_i r_i[X_i]
\]
is torsion in $B(\mathbb Q(X_1,\ldots,X_k))$. For every embedding $\sigma$ of this field into $\mathbb C$ we have
\begin{equation}\label{eq:regzero}
               \sum_i r_i\,\operatorname{BW}(\sigma X_i)=0.
\end{equation}
\end{theorem}

The symbol has zero boundary by \eqref{eq:saddle} and symmetry of $C$. Indeed the boundary equals $2\sum_{i,j}D_C C_{ij}X_i\wedge X_j$. This gives a necessary condition for membership in $\mathcal A$ without a modularity hypothesis. For the classification we need only \eqref{eq:regzero}.

\subsection{The radial coefficient}
We use \eqref{eq:cusp} with $d=1$ and $M_0$ also clearing the denominators in $f$. Fix a sufficiently large prime $p$ and set $u_i=X_i^{1/p}>0$. Define
\begin{align}
 \mathcal W(s)&=\zeta^{f(s)}
       \prod_i\left(\frac{(1-X_i)^{s_i/p}}
       {\prod_{j=1}^{s_i}(1-u_i\zeta^j)}\right)^{r_i},\qquad
 G_p=\sum_{0\le s_1,\ldots,s_k<p} \mathcal W(s),\label{eq:finite}\\
 U_p&=\prod_i\left(\frac{D_\zeta(1)^{1/p}}{D_\zeta(u_i)^{1/p}}\right)^{r_i}.
 \label{eq:Up}
\end{align}
In $\mathcal W(s)$ the rational exponent $f(s)$ of $\zeta$ is reduced modulo $p$. In $U_p$ we specify each $p$th root separately. For $w=1$ or $w=u_i$ we take
\[
 D_\zeta(w)^{1/p}:=\exp\left(\frac1p\sum_{j=1}^{p-1}j\,\operatorname{Log}(1-\zeta^j w)\right),
\]
where $\operatorname{Log}$ denotes the principal logarithm.

\begin{lemma}\label{lem:radial}
Along this path, as $t\to0^+$,
\begin{equation}\label{eq:radial}
 e^{-\Lambda/(p^2t)}\mathcal N(q)
 =\left(\frac{t}{2\pi}\right)^{(R-k)/2}
 \left(\frac{G_p U_p}{p^k\sqrt{\det H}}
  \prod_i\left[u_i^{b_i}
      \left(\frac{\sqrt{1-X_i}}{1-u_i}\right)^{r_i}\right]
  +o(1)\right).
\end{equation}
\end{lemma}

\begin{proof}
We include the calculation to specify the dependence on the multiplicities and the choice of powers of $q$. Compare \cite{GZ}. In one coordinate put $y=pnt$, $z_0=e^{-y}$, $u=e^{-y/p}$ and $n\equiv s\pmod p$. Splitting the tail into $p$ products of step $pt$ and applying Euler--Maclaurin gives
\begin{align*}
 (q^{n+1};q)_\infty
 &=e^{-\Li(z_0)/(p^2t)} A_s(u)(1+O(t)),\\
 A_s(u)&=\prod_{j=1}^p(1-u\zeta^{s+j})^{1/2-j/p}.
\end{align*}
The estimate is uniform on compact subintervals of $y>0$. The exponential follows from $\sum_{j=1}^p\Li(u\zeta^j)=\Li(u^p)/p$. Cycling the factors gives
\[
 A_0(u)=\frac{(1-z_0)^{1/2}}{1-u}\,D_\zeta(u)^{-1/p},
 \qquad \frac{A_{s+1}(u)}{A_s(u)}
      =\frac{(1-z_0)^{1/p}}{1-u\zeta^{s+1}} .
\]
For $(q)_\infty$, the residue $j=p$ instead contributes
$(e^{-pt};e^{-pt})_\infty\sim\sqrt{2\pi/(pt)}e^{-\pi^2/(6pt)}$.
The other residues are regular and $\prod_{j=1}^{p-1}(1-\zeta^j)=p$. Thus
\[
 (q)_\infty=\sqrt{2\pi/t}\,D_\zeta(1)^{-1/p}
                      e^{-\pi^2/(6p^2t)}(1+O(t)).
\]

For localization one has the uniform estimate, for all $n\ge0$,
\[
 \log|(q^{n+1};q)_\infty|
        =-\frac{\Li(e^{-pnt})}{p^2t}+O_p(1+|\log t|).
\]
In the logarithmic series $-\sum_{m\ge1}q^{(n+1)m}/(m(1-q^m))$ the terms with $p\nmid m$ satisfy the stated error bound absolutely. For $m=pj$, replace $(e^{pjt}-1)^{-1}$ by $(pjt)^{-1}$. The error $O(\min(1,1/(pjt)))$ summed with weight $1/(pj)$ again gives the bound.

In $k$ coordinates write $y=pnt$. The real exponential of the summand is governed by $\mathcal V(y)/(p^2t)$, with the linear factor $e^{-b^{\mathsf T}y/p}$. Since
$\mathcal V(y)\le\Lambda-\lambda|y-y^*|^2/2$ for the least eigenvalue $\lambda>0$ of $C$, the part $|y-y^*|>t^{2/5}$ is negligible after normalization by $e^{\Lambda/(p^2t)}$, even after multiplication by any fixed power of $t$. This follows by absorbing the linear factor in half the Gaussian bound and summing the remaining Gaussian. In the complementary region the third-order Taylor remainder in the exponent is $O_p(t^{1/5})$. On each residue class the mesh is $p^2t$ in every coordinate. The Gaussian sum is asymptotic to
\[
       (p^2t)^{-k}(2\pi p^2t)^{k/2}(\det H)^{-1/2}.
\]
Evaluating the continuous amplitudes at $y^*$ and using $(q)_n^{-1}=(q^{n+1};q)_\infty/(q)_\infty$ gives \eqref{eq:radial}.
\end{proof}

\subsection{Nonvanishing by finite differences}
It is essential that the sum over residues in \eqref{eq:finite} does not cancel. The following argument works for every fixed choice of the data in \eqref{eq:weighted}.

\begin{lemma}\label{lem:finite}
For every sufficiently large prime $p$, at any place above $p$ normalized by $v(\zeta-1)=1$,
\[
                         v(G_p)=k(p-1)/2 .
\]
\end{lemma}

\begin{proof}
Put $\pi_p=\zeta-1$, so $v(p)=p-1$. We work in a finite extension containing the algebraic numbers in \eqref{eq:finite} and a square root $\varpi$ of $\pi_p$. Bars denote reduction in its residue field. Exclude the finitely many primes at which some $X_i$, $1-X_i$ or $\det H$ is not a unit, and those dividing the denominators of $C$ or $b$. Then $u_i$ and $1-u_i$ are units, since $\bar u_i^p=\bar X_i$.

Extend $\mathcal W(s)$ by the same formula to all nonnegative integer vectors. Let $\mathbf e_i$ be the $i$th coordinate vector in $\mathbb Z^k$. For a function $g$ of $s$ define the shift and the forward difference by
\[
 (E_i g)(s)=g(s+\mathbf e_i),\qquad (\Delta_i g)(s)=g(s+\mathbf e_i)-g(s).
\]
The successive ratios are
\begin{equation}\label{eq:ratio}
 R_i(s)=\frac{\mathcal W(s+\mathbf e_i)}{\mathcal W(s)}
 =\zeta^{(Cs)_i+C_{ii}/2+b_i}
      \left(\frac{(1-X_i)^{1/p}}{1-u_i\zeta^{s_i+1}}\right)^{r_i}.
\end{equation}
All these numbers are units. For $\alpha\in\mathbb Z_{\ge0}^k$ put $|\alpha|=\sum_j\alpha_j$ and $\Delta^\alpha=\prod_j\Delta_j^{\alpha_j}$. We claim
\begin{equation}\label{eq:diffbounds}
 v(R_i-1)>\tfrac12,\qquad
 v(\Delta^\alpha R_i)\ge|\alpha|\quad (|\alpha|\ge1),\qquad
 \overline{\Delta_j R_i/\pi_p}=A_{ij},
\end{equation}
where
\[
               A=\bar C+\operatorname{diag}
                    \left(\frac{r_i\bar u_i}{1-\bar u_i}\right).
\]
The bounds in \eqref{eq:diffbounds} hold at every $s$. For the first bound, $w=(1-X_i)^{1/p}/(1-u_i)$ satisfies $w^p\equiv1\pmod{p}$ in the valuation ring by the binomial theorem. Hence $(w-1)^p\equiv0\pmod p$, giving $v(w-1)\ge(p-1)/p$. All remaining changes from $1$ in \eqref{eq:ratio} have valuation at least one.

For the second bound write $R_i$ as a rational function of the variables $\zeta^{s_j}$, taking integral representatives of the exponents modulo $p$. Its denominators are units near $(1,\ldots,1)$ modulo the maximal ideal. Replacing one variable $Z_j$ by $\zeta Z_j$ and subtracting introduces a factor $\pi_p$ in the numerator. The quotient is again an integral rational function with unit denominators there, so the bound iterates. The linear term of this same difference gives the last equality in \eqref{eq:diffbounds}. Raising $A$ entrywise to the $p$th power gives $\bar H$, so $A$ is nonsingular.

\smallskip
\noindent\emph{The leading terms of the differences.}
We prove that $v(\Delta^\alpha\mathcal W(s))\ge|\alpha|/2$ and that
\[
 \mu_\alpha=\overline{\varpi^{-|\alpha|}\Delta^\alpha \mathcal W(s)}
\]
is independent of $s$. In fact $\mu_0=1$ and
\begin{equation}\label{eq:wick}
       \mu_{\alpha+\mathbf e_i}=\sum_{j:\alpha_j>0}\alpha_j A_{ij}\mu_{\alpha-\mathbf e_j}.
\end{equation}
For the initial assertion use $\mathcal W(0)=1$ and $R_i\equiv1$ modulo the maximal ideal. Apply $\Delta^\alpha$ to $\Delta_i \mathcal W=(R_i-1)\mathcal W$ and use the finite difference product rule $\Delta_j(fg)=(\Delta_j f)(E_jg)+f\Delta_jg$. By induction, a term with no difference on $R_i-1$ has valuation strictly above $(|\alpha|+1)/2$. If $h\ge1$ differences hit this factor the bound is $h+(|\alpha|-h)/2$. Only $h=1$ survives reduction after scaling. The shifts on the lower differences do not affect their reductions. This gives \eqref{eq:wick}.

\smallskip
\noindent\emph{Nonvanishing of the top coefficient.}
Repeated use of \eqref{eq:wick} expresses $\mu_\alpha$ as a sum over all pairings of a list containing $\alpha_i$ copies of each $i$. Each pairing contributes the product of the entries $A_{ij}$ over its pairs $(i,j)$. We need $\mu_{(p-1,\ldots,p-1)}\ne0$. Over an algebraic closure of the residue field, write $A=BB^{\mathsf T}$ with $B$ invertible, by diagonalization in odd characteristic. Define a linear functional on polynomials in $Y_1,\ldots,Y_k$ by assigning to a monomial the product of the one-variable values
\[
                    Y^{2j}\longmapsto (2j-1)!!,\qquad Y^{2j+1}\longmapsto0,
                    \qquad (-1)!!=1 .
\]
Expanding the linear forms $(BY)_i$ shows that the value on $\prod_i(BY)_i^{\alpha_i}$ is $\mu_\alpha$. Indeed each matched pair contributes $\sum_\ell B_{i\ell}B_{j\ell}=A_{ij}$. This functional vanishes on the ideal $(Y_1^p,\ldots,Y_k^p)$, since every even exponent at least $p$ gives a factor $p$ in the double factorial. An invertible linear change induces an automorphism of the quotient in characteristic $p$. Its top homogeneous component is one-dimensional, spanned by $\prod_iY_i^{p-1}$, of value $((p-2)!!)^k\ne0$. The desired nonvanishing follows.

Finally,
\[
 G_p=\left.\prod_{i=1}^k\left(\sum_{h=0}^{p-1}
               \binom{p}{h+1}\Delta_i^h\right)\mathcal W\right|_{s=0}
\]
by summing $E_i^s=(1+\Delta_i)^s$ for $0\le s<p$. Each index $h<p-1$ contributes a binomial factor divisible by $p$ and hence costs at least $p-1$ in valuation, more than $(p-1)/2$. Only the term with all indices $p-1$ attains the asserted valuation, by the nonvanishing just proved.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:positive}}
Take $F$ to be the normal closure of the field generated by the $X_i$ and take $d=1$. Suppose some $\sigma\in\operatorname{Gal}(F/\mathbb Q)$ gives a nonzero sum in \eqref{eq:regzero}. All $X_i$ are real, so the Bloch--Wigner regulator of $\sigma\xi-\xi$ is nonzero. In particular this difference has infinite order. By \eqref{eq:Up},
\[
                       (U_p^{-2D_C})^p=P_\zeta(\xi).
\]
Lemma~\ref{lem:Kummer} implies $[T_p(U_p):T_p]=p$, since $U_p^p\in\mathcal H_p$.

If $\mathcal N$ belonged to $\mathcal A$, apply Proposition~\ref{prop:rhs} with $\beta_p=\Lambda/p^2$, power $(R-k)/2$ and only the frequency zero. In \eqref{eq:radial}, $G_p$ is a nonzero element of $\mathcal H_p$ by Lemma~\ref{lem:finite}. The factors $u_i^{b_i}$ and the square roots in the coefficient can be included by enlarging $E_p$ in steps of bounded degree. The factor $(2\pi)^{(R-k)/2}$ is fixed and may be absorbed in $\mathcal C$. We obtain $U_p\in\operatorname{span}_{E_p}\mathcal C$ with $[E_p:T_p]$ prime to $p$, contradicting \eqref{eq:fixed}. This proves \eqref{eq:regzero}. By the regulator theorem for the Bloch group of a number field (see \cite[Section~2]{Zag}), the common kernel over all embeddings is torsion. This proves the theorem. \qed

\section{Reduction to three coefficients}\label{sec:three}

For \eqref{eq:Sk} we have
\[
 C_{ij}=2(\min(i,j)-1+a),\qquad b_i=i,\qquad
 r_i=1\ (i<k),\qquad r_k=2 .
\]
The matrix is positive definite because its quadratic form is twice $aN_1^2+N_2^2+\cdots+N_k^2$ in the invertible coordinates $N_i$. Let $x\in(0,1)$ be the unique root of $1-x=x^a$, and set
\[
 c=\frac{x}{1-x},\qquad c_i=c+i\ (0\le i\le k),\qquad
 X_i=1-\frac1{c_i^2}\ (1\le i<k),\qquad X_k=1-\frac1{c_k}.
\]
These are the saddle coordinates. Indeed $X_i=c_{i-1}c_{i+1}/c_i^2$ for $i<k$, and $X_k=c_{k-1}/c_k$. Hence $\prod_{j=i}^kX_j=c_{i-1}/c_i$. The first equation of \eqref{eq:saddle} reads $c_1^{-2}=x^{2a}$ and each successive quotient reads $(c_{i-1}/c_i)^2=(\prod_{j=i}^kX_j)^2$. This also covers $k=1$. The coordinates generate $\mathbb Q(x)$ since their product is $x$.

The five-term relation and reflection give
\[
 \operatorname{BW}(1-z)=-\operatorname{BW}(z),\qquad
 2\operatorname{BW}(z)=\operatorname{BW}(z^2)+2\operatorname{BW}\left(\frac{z}{1+z}\right).
\]
For each embedding $\sigma$, apply the second relation to $z=\sigma(1/c_i)$ for $1\le i<k$. Then $z/(1+z)=\sigma(1/c_{i+1})$ since $c_{i+1}=c_i+1$. Using $1/c_1=1-x$ at the last step gives
\begin{align*}
 \sum_i r_i\operatorname{BW}(\sigma X_i)
 &=-\sum_{i<k}\operatorname{BW}(\sigma(c_i^{-2}))
       -2\operatorname{BW}(\sigma(c_k^{-1}))\\
 &=-2\operatorname{BW}(\sigma(c_1^{-1}))=2\operatorname{BW}(\sigma x).
\end{align*}
If $S_{k,a}\in\mathcal A$, Theorem~\ref{thm:positive} now gives $\operatorname{BW}(\sigma x)=0$ for every $\sigma$. Thus every conjugate of $x$ is real, so $x$ is totally real.

\begin{lemma}\label{lem:real}
For positive rational $a$, the root $x$ of $1-x=x^a$ in $(0,1)$ is totally real if and only if $a\in\{1/2,1,2\}$.
\end{lemma}
\begin{proof}
Write $a=m/n$ in lowest terms and put $w=x^{1/n}$. Then $w^m+w^n=1$ and $\mathbb Q(w)=\mathbb Q(x)$ by B\'ezout, since $w^n=x$ and $w^m=1-x$. For $m=n$ we have $a=1$ and $x=1/2$. Otherwise let $M=\max(m,n)$, $N=\min(m,n)$. The polynomial $t^M+t^N-1$ has only one positive root and at most one negative root. For $M$ odd there is no negative root, since $s^N-s^M<1$ for $s>0$ when $N$ is even. For $M$ even, $N$ is odd and $s^M-s^N=1$ has a unique solution $s>1$.

The number $w$ is an irrational algebraic unit. If it is totally real, it is quadratic, with conjugate $-1/w$. Its trace $w-1/w$ is an integer. Since $w^M+w^N\le w^2+w$ and $0<w<1$, we have $-1\le w-1/w<0$. Thus $w^2+w=1$, forcing $(M,N)=(2,1)$. Conversely the resulting two roots $x$ belong to $\mathbb Q(\sqrt5)$.
\end{proof}

The tangential estimate of Proposition~\ref{prop:two} already excludes $a=2$, and \eqref{eq:BM} handles $a=1$. The remaining coefficient $1/2$ requires a different choice of the root of $q$.

\section{The coefficient one half at odd order}\label{sec:ct}
Write $S_k=S_{k,1/2}$. We use the second path in \eqref{eq:cusp}, with $d=d_2$ the largest power of two dividing $M_0$. Fix a prime $p>3$ with $p\nmid M_0$. The roots of unity used below are
\[
 \zeta=e^{2\pi i/p},\qquad h=e^{\pi i/p}=-\zeta^{(p+1)/2},\qquad Q=e^{\pi i/3}.
\]
Thus $q=\zeta e^{-t}$ and $q^{1/2}=h e^{-t/2}$, with $h^2=\zeta$ and $h^p=-1$. The prime $p$ stays fixed as $t\to0^+$.

Set $F=\mathbb Q(Q)$. Then $F\cap L_p=\mathbb Q$. Let $w_0$ be the unique sixth root of unity with $w_0^p=Q$. The $p$ roots of $w^p=Q$ are $w_j=\zeta^j w_0$ for $0\le j<p$. Choose $H_Q$ satisfying
\begin{equation}\label{eq:radical}
               H_Q^p=\frac{D_\zeta(w_0^{-1})}{D_\zeta(w_0)} .
\end{equation}
Different choices of $H_Q$ differ by a power of $\zeta$. The symbol $\xi_0=2([Q^{-1}]-[Q])$ has zero boundary since $1-Q=Q^{-1}$. Its Bloch--Wigner regulator is $-4\operatorname{Cl}_2(\pi/3)\ne0$, where
\[
 \operatorname{Cl}_2(x)=\Im\Li(e^{ix})=-\int_0^x\log|2\sin(u/2)|\,du .
\]
Complex conjugation sends $\xi_0$ to $-\xi_0$. Since $P_\zeta(\xi_0)=(H_Q^2)^p$, Lemma~\ref{lem:Kummer} gives $[T_p(H_Q):T_p]=p$ for all sufficiently large $p$.

For integers $r,\ell\ge0$ let $s\in\{0,\ldots,p-1\}$ be the residue of $r$ modulo $p$ and put
\[
 J_{r,\ell}=\sum_{n\ge r}
 \frac{q^{n^2/2+(1+\ell)n}}{(q)_{n-r}(q)_{n+r+1}},
 \qquad J_r=J_{r,0},\quad Y=t(r+1/2).
\]
The shifts in $\ell$ give a recurrence in Section~\ref{sec:endpoint}. Only $\ell=0$ occurs in \eqref{eq:bailey}, which gives
\[
        S_k(q)=\sum_{r\ge0}q^{kr(r+1)-r}(1-q^{2r+1})J_r .
\]
\subsection{The two families of stationary points}

\begin{lemma}\label{lem:ct}
For fixed $p,\ell$, uniformly in $r\ge0$, we have
\[
 |J_{r,\ell}|\ll t^{-C}e^{Y^2/(2t)+Y/2}
\]
for some $C>0$. For $0\le Y\le\varepsilon$ with $\varepsilon>0$ sufficiently small and
$r\equiv s\pmod p$, we have
\begin{equation}\label{eq:ct-expansion}
 J_{r,\ell}=\sqrt t\left(e^{\Phi(Y)/t}A_{s,\ell}(Y)
 +e^{\overline{\Phi(Y)}/t}\widetilde A_{s,\ell}(Y)\right)
 +O\left(t^{3/2}e^{Y^2/(2t)}\right).
\end{equation}
Here the phases and amplitudes are real analytic in $Y$ near zero,
$\Re\Phi(Y)=Y^2/2$, and
\begin{equation}\label{eq:ct-phase}
 \Phi(Y)=-\frac{2i}{p^2}\operatorname{Cl}_2(\pi/3)+(1-Q)Y^2+O(Y^3).
\end{equation}
The numbers $A_{s,\ell}(0)$ and $A_{s,\ell}'(0)$ belong to
$H_Q(2\pi\sqrt3)^{-1/2}\mathbb Q(\zeta_{24p})$, where
$\zeta_d=e^{2\pi i/d}$. In particular,
\begin{equation}\label{eq:ct-v}
 A_{0,\ell}(0)=\frac{e^{i\pi/4} H_Q}{\sqrt{2\pi\sqrt3}}
 \sum_{j=0}^{p-1}
 \frac{c_j}{\prod_{a=0}^{\ell-1}(1+h^3 w_j\zeta^a)}
\end{equation}
for some $c_j\in\mathbb Q(\zeta_{24p})^\times$ independent of $\ell$.
Analogous assertions hold for $\widetilde A$ with $Q$ replaced by $\bar Q$.
\end{lemma}

\begin{proof}
\emph{The integral.}
Write $\operatorname{CT}_z$ for the coefficient of $z^0$ in the Laurent expansion on the annulus $|z|>1$.
Euler's two series for a product and its reciprocal give
\[
 J_{r,\ell}=q^{r^2/2+(1+\ell)r}\operatorname{CT}_z
 z^{2r+1}\frac{(-q^{r+3/2+\ell}z;q)_\infty}{(z^{-1};q)_\infty}.
\]
Indeed, the two summation indices are $n-r$ and $n+r+1$.
Use the circle $z=e^{v+i\theta}$ with
$v=Y/2+(1+\ell)t/2$ and put $\lambda=-h\zeta^{r+1+\ell}$, so $\lambda^p=1$.
We obtain
\begin{equation}\label{eq:ct-int}
\begin{aligned}
 J_{r,\ell}
 &=h^{r^2}\zeta^{(1+\ell)r}
 e^{Y^2/(2t)+Y/2+(3+4\ell)t/8}\\
 &\qquad{}\times\frac{1}{2\pi}\int_0^{2\pi}
 e^{2iY\theta/t}
 \frac{(\lambda e^{-v+i\theta};q)_\infty}
      {(e^{-v-i\theta};q)_\infty}\,d\theta .
\end{aligned}
\end{equation}
For $|u|\le e^{-t/2}$, expanding the logarithm and separating the
multiples of $p$ gives
\[
 \log (u;q)_\infty
 =-\sum_{n\ge1}\frac{u^n}{n(1-q^n)}
 =-\frac{\Li(u^p)}{p^2t}+O(1+|\log t|).
\]
For $p\nmid n$ the denominators $1-q^n$ are bounded away from zero,
and for $p\mid n$ we use $(1-e^{-nt})^{-1}=(nt)^{-1}+O(1)$.
In \eqref{eq:ct-int} the two dilogarithms are conjugate, proving the global bound.

\smallskip
\noindent\emph{Uniformity near the cuts.}
Let
\[
 \mathcal D(u)=\prod_{a=0}^{p-1}(1-\zeta^a u)^{1/2-a/p},
 \qquad b=(1+\ell)/2.
\]
Away from the cuts $u^p\in[1,\infty)$, the relation to the polynomial $D_\zeta$ from Section~\ref{sec:arith} is $\mathcal D(u)^p=(1-u^p)^{p/2}/D_\zeta(u)$, with principal logarithms. On compact subsets of this domain we have
\begin{equation}\label{eq:ct-em}
 (e^{-bt}u;q)_\infty
 =e^{-\Li(u^p)/(p^2t)}\mathcal D(u)(1-u^p)^{-b/p}(1+O(t)),
\end{equation}
with principal logarithms and the same error bound for every fixed
number of derivatives of the relative error. This follows by
Euler--Maclaurin applied in each residue class $a$ to
$\log(1-\zeta^a u e^{-x})$ with step $pt$ and shift $(a+b)t$.
The sum of its integrals over $x\ge0$ is $-\Li(u^p)/p$, by the
product over the $p$th roots of unity. Derivative bounds follow by
holomorphy on slightly larger compact sets.

Put $u_\pm=e^{-Y/2\pm i\theta}$. Since $\lambda^p=1$, the phase in \eqref{eq:ct-int} is
\[
 \Psi(\theta,Y)=\frac{Y^2}{2}+2iY\theta+
          \frac{\Li(u_-^p)-\Li(u_+^p)}{p^2}.
\]
For real $\theta$ the real part of this phase is $Y^2/2$.
To keep \eqref{eq:ct-em} uniform as $Y$ tends to zero, deform the
circle outwards near each $\theta=2\pi j/p$. More precisely, take
$\theta=x-i\rho(x)$, where the smooth nonnegative function $\rho$ is a
small positive constant on $|x-2\pi j/p|\le\eta$ and vanishes for
$|x-2\pi j/p|\ge 2\eta$ outside all these arcs. No denominator pole
is crossed. On the displaced arcs the derivative of the real part is
\[
 \frac{\partial}{\partial\rho}\Re\Psi(x-i\rho,Y)
 =2Y+\frac{1}{p}\log |(1-u_+^p)(1-u_-^p)|.
\]
It is bounded above by a negative constant for sufficiently small
$\eta$, $\max\rho$ and $\varepsilon$. Here the real part of the dilogarithm
extends continuously across its cut, and the inequality integrates
also across its logarithmic singularity. Thus the central arcs where
$\rho$ is constant have a uniform exponential saving.

To justify the last estimate even at numerator zeros, on compact
sets of $u$ we have the uniform upper bound
\[
 t\log |(e^{-bt}u;q)_\infty|
 \le -p^{-2}\Re\Li(u^p)+o(1).
\]
Indeed, truncate each $\log|1-\zeta^a u e^{-x}|$ from below at $-B$.
The truncated Riemann sums converge uniformly, with exponentially
decreasing tails. The change of each integral is $O(e^{-B})$ uniformly,
by $|1-\zeta^a u e^{-x}|\ge |1-|u|e^{-x}|$. Let $B$ tend to infinity.
The denominator on the central arcs stays away from the cuts.
On the transition arcs \eqref{eq:ct-em} applies to both products.
There and on the real arcs away from stationary points the derivative
of the phase is bounded away from zero. With a smooth partition of
unity, repeated integration by parts therefore gives
$O(t^N e^{Y^2/(2t)})$ for any fixed $N$ from these portions.

\smallskip
\noindent\emph{Stationary phase.}
On the remaining real arcs the stationary equation is
\[
 \Psi_\theta=i\left(2Y+\frac1p\log|1-u_+^p|^2\right)=0.
\]
At $Y=0$ its solutions are $e^{ip\theta}=Q,\bar Q$.
For the first family choose $\theta_j$ so that $e^{i\theta_j}=w_j$, and let $\theta_j(Y)$ be the
nearby stationary point, $\theta_j(0)=\theta_j$. Direct differentiation
at $(\theta_j,0)$ gives
\[
 \Psi_Y=2i\theta_j+\frac{i\pi}{3p},\quad
 \Psi_{\theta\theta}=i\sqrt3,\quad
 \Psi_{\theta Y}=\frac{3i}{2},\quad
 \Psi_{YY}=1-\frac{i\sqrt3}{4}.
\]
Consequently $\theta_j'(0)=-\sqrt3/2$. Subtract the linear term by setting
\[
 \Phi(Y)=\Psi(\theta_j(Y),Y)-i(2\theta_j+\pi/(3p))Y.
\]
This is independent of the lift $\theta_j$. Its second derivative at
zero is $\Psi_{YY}-\Psi_{\theta Y}^2/\Psi_{\theta\theta}=1-i\sqrt3$,
giving \eqref{eq:ct-phase}. The opposite stationary points give
$\overline{\Phi(Y)}$. The factor
\[
 h^{r^2}\zeta^{(1+\ell)r}\exp\!\big(i(2\theta_j+\pi/(3p))(r+1/2)\big)
\]
has period $p$ in $r$, since the first and last factors both change
sign under $r\mapsto r+p$.

The ordinary one-dimensional stationary phase formula now gives
\eqref{eq:ct-expansion}. More explicitly, the contribution to $A_{s,\ell}(Y)$
is the entire periodic product displayed above multiplied by
\[
 \frac{e^{i\pi/4+Y/2}}{\sqrt{2\pi(-i\Psi_{\theta\theta})}}\,
 \frac{\mathcal D(\lambda u_+)}{\mathcal D(u_-)}
 \left(\frac{1-u_+^p}{1-u_-^p}\right)^{-b/p},
\]
evaluated at $\theta_j(Y)$, with powers in the quotient taken
separately. Nondegeneracy and the derivative bounds in
\eqref{eq:ct-em} make the error uniform for small $Y$.
All the logarithmic derivatives of the displayed factors at zero
are in $\mathbb Q(\zeta_{24p})$, as is seen by differentiating the
products and the phase.

Finally, the identity
\[
 \frac{\mathcal D(\zeta w)}{\mathcal D(w)}
   =\frac{(1-w^p)^{1/p}}{1-w}
\]
follows by cycling the factors, using the principal logarithms.
Thus at $Y=0$ the ratio of the $\mathcal D$ factors differs from
$\mathcal D(w_0)/\mathcal D(w_0^{-1})$ by a nonzero element of
$\mathbb Q(\zeta_{6p})$. By the relation between $\mathcal D$ and $D_\zeta$ and the choice of $H_Q$ in \eqref{eq:radical},
\[
 \left(\frac{\mathcal D(w_0)}{H_Q\,\mathcal D(w_0^{-1})}\right)^p
 =\left(\frac{(1-Q)^{1/2}}{(1-Q^{-1})^{1/2}}\right)^p=\bar Q^{\,p}.
\]
Thus the quotient on the left before raising to the $p$th power is $\bar Q$ times a power of $\zeta$. When $s=0$ take $r=0$. Increasing $\ell$ by one
multiplies $\mathcal D(\lambda w_j)$ by
$e^{-i\pi/(3p)}/(1+h^3\zeta^\ell w_j)$, and the factor involving $b$
contributes $e^{i\pi/(3p)}$. This proves \eqref{eq:ct-v}.
\end{proof}

\subsection{The contribution from the endpoint}\label{sec:endpoint}

We show that the two oscillatory terms survive the summation over $r$.
The calculation uses a two-dimensional recurrence and a reduction modulo
$1-\zeta$. In this subsection $p\ge5$ is prime and $p\nmid k^2-k+1$.
We use the notation of Lemma~\ref{lem:ct} and write $K=\mathbb Q(\zeta)$.

\begin{proposition}\label{prop:endpoint}
Along $q=\zeta e^{-t}$ with $q^{1/2}=he^{-t/2}$,
\[
 S_k(q)=\sqrt t\left(C_Q e^{\Phi(0)/t}
             +C_{\bar Q} e^{\overline{\Phi(0)}/t}\right)+O(t).
\]
The coefficient $C_Q$ is a nonzero $K(Q)$-linear combination of $A_{0,0}(0)$ and $A_{0,1}(0)$. In particular it is the common factor in \eqref{eq:ct-v} times a nonzero element of $\mathbb Q(\zeta_{24p})$. The same statements hold for $C_{\bar Q}$ with $Q$ replaced by $\bar Q$ and $A$ by $\widetilde A$.
\end{proposition}

\begin{proof}
\emph{The two amplitudes.}
We give the calculation for $Q$. The other saddle uses $\bar Q$ and $\widetilde A$ throughout. Recall that $Y=t(r+1/2)$ and $s\equiv r\pmod p$. Form the column vectors
\[
 A_s(Y)=\binom{A_{s,0}(Y)}{A_{s,1}(Y)},\qquad
 V=A_0(0)=\binom{A_{0,0}(0)}{A_{0,1}(0)}.
\]
Extend $A_s$ periodically in $s$, so $A_p=A_0$. The first coordinate gives the amplitude occurring in $J_r$. We extract it using
\[
 \mathbf e_1^{\mathsf T}=(1,0),\qquad \mathbf e_1^{\mathsf T}\,A_s(Y)=A_{s,0}(Y).
\]
Put $\kappa=k-1+Q$.
Thus $\Re\kappa=k-1/2>0$. We first obtain the two recurrences we need.
Set $x=q^{-r}$, $u=q^{r+2}$, $\delta=q^{3/2}$. Cancelling the last
factors in one or both finite products gives
\begin{align*}
 J_{r,\ell}-xJ_{r,\ell+1}
   &=J_{r+1,\ell}-uJ_{r+1,\ell+1},\\
 J_{r,\ell}-(q^{-r}+q^{r+1}+\delta q^\ell)J_{r,\ell+1}
   +qJ_{r,\ell+2}&=0 .
\end{align*}
In the second equality the term with $n=r$ disappears after cancellation,
and the change of index is $n\mapsto n-1$.
In particular the step from $r$ to $r+1$ on the column
$(J_{r,0},J_{r,1})^{\mathsf T}$ is the linear map
\begin{equation}\label{eq:endT}
 T(x,u,\delta)\binom{j}{b}=\binom{c+u b_+}{b_+},\qquad
 c=j-xb,\qquad b_+=\frac{1-x/u}{\delta}c+\frac{x}{u}b .
\end{equation}

\smallskip
\noindent\emph{Independence over $K$.}
We show that the two entries of $V$ are linearly independent over $K$.
Indeed, write $v_\ell=A_{0,\ell}(0)$. By Lemma~\ref{lem:ct},
$v_{\ell+p}=Qv_\ell$, since the product of $p$ consecutive
factors $1+h^3w\zeta^j$ is $1-Q=Q^{-1}$ for $w^p=Q$.
The $p$ values $v_0,\ldots,v_{p-1}$ cannot all vanish.
To see this, multiply the functions
$\prod_{j=0}^{\ell-1}(1+h^3w\zeta^j)^{-1}$ by their common denominator
with $\ell=p-1$. The resulting polynomials have degrees
$p-1,p-2,\ldots,0$, so their evaluation matrix at the $p$ distinct
points $w$ is invertible. The weights in Lemma~\ref{lem:ct} are nonzero.
The second recurrence at $r=0$ now gives
\[
 v_\ell-(1+\zeta+h^3\zeta^\ell)v_{\ell+1}
      +\zeta v_{\ell+2}=0.
\]
Here and below one may compare the two leading oscillations separately.
Indeed, their phase difference at zero is a nonzero imaginary constant,
so the quotient of their exponentials can approach any point
on the unit circle. Thus $V\ne0$ and the $p$ steps of this recurrence
give a matrix over $K$ taking $V$ to $QV$. Since $Q\notin K$ for
$p\ge5$, the line of $V$ cannot be defined over $K$.

\smallskip
\noindent\emph{The transfer matrices.}
Let $I$ be the $2\times2$ identity matrix. For $0\le s<p$ define
\[
 T_s(Y)=T(\zeta^{-s}e^Y,\zeta^{s+2}e^{-Y},h^3),\qquad
 P_0(Y)=I,\qquad P_{s+1}(Y)=T_s(Y)P_s(Y).
\]
The $2\times2$ matrices $P_s=P_s(0)$ and $B_s=P'_s(0)$ give the value and first derivative of the product at $Y=0$. Primes on $P_s,T_s$ and $A_s$ denote differentiation in $Y$. Comparing the constant and linear terms in the transfer gives
\begin{align}
 A_s(0)&=P_s V,\nonumber\\
 A'_s(0)&=P_s A'_0(0)+\bigl(B_s+2s(Q-1)P_s\bigr)V.
 \label{eq:endder}
\end{align}
In fact the shift $Y\mapsto Y+t$ introduces
$e^{\Phi'(Y)}=1+2(1-Q)Y+O(Y^2)$ on the left of the transfer.
For a direct justification of the comparison, first take $r$ fixed
to compare the constants. Then take $r\equiv s\pmod p$ with
$r=t^{-1/3}+O(1)$, subtract the constant terms inside each oscillatory amplitude, keeping both exponentials intact, and divide by $Y$.
The errors $O(t)/Y$ tend to zero, and
$(\Phi(Y)-\Phi(0))/t=O(t^{1/3})$, so the same separation of
oscillations applies to the linear terms. This proves \eqref{eq:endder}
by iteration through $s=p$.

In particular $P_p V=V$. Independence over $K$ gives $P_p=I$.
Also $T_{p-1}(0)=I$ and $T_{p-2-s}(0)=T_s(0)^{-1}$ by
\eqref{eq:endT}, since the inverse interchanges $x$ and $u$.
Working backwards from $P_{p-1}=I$ gives $P_{p-1-s}=P_s$.

\smallskip
\noindent\emph{Cancellation in the sum over $r$.}
Let $\alpha(s)$ and $\beta(s)$ be the exponents in the Bailey multiplier. Write $\Delta_s$ for the difference of their phases and $\Sigma_s$ for the sum. Explicitly,
\[
 \begin{aligned}
 \alpha(s)&=ks(s+1)-s, & \beta(s)&=ks(s+1)+s+1,\\
 \Delta_s&=\zeta^{\alpha(s)}-\zeta^{\beta(s)}, &
 \Sigma_s&=\zeta^{\alpha(s)}+\zeta^{\beta(s)} .
 \end{aligned}
\]
Since $\Delta_{p-1-s}=-\Delta_s$, we have
\begin{equation}\label{eq:endzero}
 \sum_{s=0}^{p-1}\Delta_s P_s=0 .
\end{equation}

The multiplier of $J_{r,0}$ in \eqref{eq:bailey} is
\[
 e^{-kY^2/t+(k/4-1/2)t}
 \left(\zeta^{\alpha(s)}e^Y-\zeta^{\beta(s)}e^{-Y}\right).
\]
The global estimate of Lemma~\ref{lem:ct} makes the part
$Y\ge t^{2/5}$ smaller than every power of $t$.
Write $z=Y/\sqrt t$ and $\gamma=\Phi'''(0)/6$, the cubic coefficient of $\Phi$.
On removing $\sqrt t\,e^{\Phi(0)/t}$, the summand for this saddle becomes
\[
 \begin{aligned}
 e^{-\kappa z^2}\mathbf e_1^{\mathsf T}\,\Bigl\{
 &\Delta_s A_s(0)
 +\sqrt t\,z\bigl(\Sigma_s A_s(0)+\Delta_s A'_s(0)\bigr)\\
 &+\sqrt t\,\gamma z^3\Delta_s A_s(0)\Bigr\}
 +O\bigl(t(1+z^6)e^{-c z^2}\bigr)
 \end{aligned}
\]
for some $c>0$. The errors sum to $O(\sqrt t)$.
For each residue the shifted Euler--Maclaurin formula applied to these
polynomials times a Gaussian reads
\[
 \sum_{j\ge0}f\bigl((pj+s+1/2)\sqrt t\bigr)
 =\frac{1}{p\sqrt t}\int_0^\infty f(z)\,dz
 +\left(\frac12-\frac{s+1/2}{p}\right)f(0)+O(\sqrt t).
\]
Equation~\eqref{eq:endzero} cancels the first Gaussian integral and the
cubic correction. The linear term uses
$\int_0^\infty z e^{-\kappa z^2}\,dz=1/(2\kappa)$.
Substitution of \eqref{eq:endder} eliminates $A'_0(0)$.
Combining the endpoint weight with the phase derivative gives
\[
 \kappa(p-2s-1)+2s(Q-1)=-k(2s+1)+p\kappa-(Q-1).
\]
The last two terms are independent of $s$ and drop out by \eqref{eq:endzero}. Collecting the remaining terms gives a $2\times2$ matrix $W$ over $K$. The first component of $WV$ determines $C_Q$ by
\begin{equation}\label{eq:endW}
 \begin{aligned}
 W&=\frac12\sum_{s=0}^{p-1}\left[
  \bigl(\Sigma_s-k(2s+1)\Delta_s\bigr)P_s+\Delta_s B_s\right],\\[4pt]
 C_Q&=\frac{\mathbf e_1^{\mathsf T}\,W\,V}{p\kappa}
     =\frac{(WV)_1}{p\kappa}.
 \end{aligned}
\end{equation}
By Lemma~\ref{lem:endred} below, $W$ is invertible, so its first row $\mathbf e_1^{\mathsf T}\,W$ is nonzero. Hence $(WV)_1$ is a linear combination of the two entries of $V$ with coefficients in $K$ that are not both zero. Independence over $K$ gives $(WV)_1\ne0$ and therefore $C_Q\ne0$.
\end{proof}

\begin{lemma}\label{lem:endred}
In the localization of $\mathbb Z[\zeta]$ at $(1-\zeta)$, the matrix
$W/p$ is integral and
\[
 \frac Wp\equiv(kI-R)^{p-1}\pmod{1-\zeta},\qquad
 R=\begin{pmatrix}1&-1\\1&0\end{pmatrix}.
\]
In particular $W$ is invertible, since $\det(kI-R)=k^2-k+1$ is nonzero modulo $p$.
\end{lemma}

\begin{proof}
\emph{Reduction to polynomials.}
For a polynomial or power series $f$, write $[Z^j]f$ for the coefficient of $Z^j$ and likewise for $[s^m]f$. For matrices these operations act entry by entry.

In the transfer matrices and in \eqref{eq:endW} replace $\zeta$ by an indeterminate $X$ and $h$ by $-X^{(p+1)/2}$.
All entries are Laurent polynomials over $\mathbb Z[1/2]$.
At $X=1$ we have $P_s=I$, $\Delta_s=0$ and $W(1)=pI$.
Both $P_p-I$ and $\sum_{s=0}^{p-1}\Delta_sP_s$ vanish at $X=1,\zeta$.
Their entries are therefore divisible by $X^p-1$.

Work in $\mathbb F_p[Z]/(Z^p)$ and put
$X=\exp Z=\sum_{j=0}^{p-1} Z^j/j!$. Thus $P_p=I$ and
$\sum_s\Delta_sP_s=0$ in this ring. We first construct a polynomial in
a formal variable $s$ satisfying
\[
 P(s+1,Z)=T_s(0)P(s,Z),\qquad P(0,Z)=I,\qquad
 P(s,Z)=\sum_{j=0}^{p-1}P_j^*(s)Z^j .
\]
Here $X^{\alpha(s)}$ and similar expressions denote truncated exponentials
$\exp(\alpha(s)Z)$. The coefficient $P_j^*(s)$ can be chosen of degree
at most $2j$, with coefficient $(-R)^j/j!$ at $s^{2j}$.

Indeed, the coefficient of $Z^i$ in $T_s(0)$ has degree at most $i$,
and \eqref{eq:endT} gives $T_s(0)=I-2(s+1)RZ+O(Z^2)$.
Start with $P_0^*=I$. At step $j\ge1$, the required forward difference
of $P_j^*$ is a polynomial $f(s)$ of degree at most $2j-1\le2p-3$
formed from earlier coefficients. Its sum over $s=0,\dots,p-1$ is zero,
since the earlier polynomials agree with the actual transfer products
at those integers and $P_p=I$. Thus the coefficient of $s^{p-1}$
in $f$ is zero, by the power sums in $\mathbb F_p$.
This suffices to solve the difference equation as a polynomial identity.
Indeed, eliminate descending degrees $m$ by subtracting multiples of
$(s+1)^{m+1}-s^{m+1}$, skipping $m=p-1$. For $p<m+1\le2p-2$,
the latter difference has zero coefficient at $s^{p-1}$ by the
binomial theorem in characteristic $p$. Take the additive constant to be zero. Since $2j$ is prime to $p$, comparing top coefficients gives
$2j[s^{2j}]P_j^*=-2R[s^{2j-2}]P_{j-1}^*$, as claimed.

\smallskip
\noindent\emph{The coefficients below degree $p-1$.}
We now differentiate the polynomials in the formal variable $s$ before evaluating at integers. The derivative $T'_s(0)$ is still taken with respect to $Y$. Since $\partial_s T_s(0)=-Z T'_s(0)$, differentiating the
transfer and using the initial value yields
\[
 Z B_s=-\partial_sP(s,Z)+P(s,Z)\partial_sP(0,Z)\pmod{Z^p}.
\]
Here $\partial_sP(0,Z)$ means $\left.\partial_sP(s,Z)\right|_{s=0}$.
The formula determines $B_s$ through degree $p-2$, which suffices
because $\Delta_s$ is divisible by $Z$. The last term disappears
after summation against $\Delta_s/Z$, since
$\partial_sP(0,Z)$ is divisible by $Z$ and $\sum_s\Delta_sP_s=0$.
Also $\partial_s\Delta_s/Z=k(2s+1)\Delta_s-\Sigma_s$
through degree $p-2$. Thus for $0\le j\le p-2$ the coefficient
of $Z^j$ in $W$ is
\[
 -\frac12\sum_{s\in\mathbb F_p}\partial_s
   \bigl([Z^{j+1}]\Delta_s P(s,Z)\bigr).
\]
The differentiated polynomial has degree at most $2j$, since
$\deg(\alpha(s)^i-\beta(s)^i)\le2i-1$ for $i\ge1$. Its coefficient at $s^{p-1}$ is zero
because it is a derivative. Hence its sum vanishes.

\smallskip
\noindent\emph{The coefficient of $Z^{p-1}$.}
At degree $p-1$ there is one further term, from differentiating the
exponentials in $\Delta_s$ at order $p$. More explicitly, put
\[
 U(s)=\sum_{i=1}^{p-1}
  \frac{\alpha(s)^i-\beta(s)^i}{i!}P_{p-i}^*(s).
\]
Directly from \eqref{eq:endW}, the coefficient of $Z^{p-1}$ is the
sum over $\mathbb F_p$ of
\[
 -\frac12 U'(s)-
 \frac{\alpha'(s)\alpha(s)^{p-1}-\beta'(s)\beta(s)^{p-1}}{2(p-1)!}I .
\]
The degree is at most $2p-2$. The coefficient at $s^{p-1}$ is $-I$,
since only the second term contributes, with numerator coefficient
$(k-1)^p-(k+1)^p=-2$ and $(p-1)!=-1$ in $\mathbb F_p$. Indeed for $g=\alpha,\beta$ use the integral polynomial identity
$[s^{p-1}]\bigl(g'g^{p-1}\bigr)=[s^p]g^p$ before reduction modulo $p$.
For the coefficient at $s^{2p-2}$ use
$[s^{2i-1}](\alpha(s)^i-\beta(s)^i)=-2i k^{i-1}$.
Including the second term, which supplies $i=p$, this gives
\[
 (2p-1)\sum_{i=1}^p
 \frac{k^{i-1}(-R)^{p-i}}{(i-1)!(p-i)!}
 =(kI-R)^{p-1}.
\]
The power sums over $\mathbb F_p$ now give
\[
 W(\exp Z)\equiv \bigl(I-(kI-R)^{p-1}\bigr)Z^{p-1}\pmod{Z^p}.
\]

Since $X-1=Z+O(Z^2)$, the same congruence holds with $X-1$ in place
of $Z$. In characteristic zero we have $W(1)=pI$ exactly. At $X=\zeta$, terms of degrees $1$ through $p-2$ in $X-1$ have coefficients divisible by $p$, and terms of degree at least $p$ are divisible by $(1-\zeta)^p$. Finally $p=\prod_{j=1}^{p-1}(1-\zeta^j)$ implies
$(\zeta-1)^{p-1}/p\equiv-1\pmod{1-\zeta}$, proving the lemma.
\end{proof}

\section{Completion of the proof of Theorem~\ref{thm:main}}

Suppose $S_{k,1/2}\in\mathcal A$. Use \eqref{eq:cusp} with $d=d_2$ for arbitrarily large primes $p\nmid M_0(k^2-k+1)$. Proposition~\ref{prop:endpoint} gives two distinct real frequencies, since $\operatorname{Cl}_2(\pi/3)>0$. At the frequency $-2\operatorname{Cl}_2(\pi/3)/p^2$ the coefficient of $\sqrt t$ is
\[
 C_Q=\frac{H_Q}{\sqrt{2\pi\sqrt3}}\,\lambda_p,
 \qquad 0\ne \lambda_p\in\mathbb Q(\zeta_{24p}).
\]
By Proposition~\ref{prop:rhs} it belongs to the $E_p$-span of a fixed finite set $\mathcal C$. Enlarge $E_p$ by $\zeta_{24}$, a step of degree prime to $p$ for large $p$. Multiplying by $\sqrt{2\pi\sqrt3}/\lambda_p$, we obtain
\begin{equation}\label{eq:span}
 H_Q\in\operatorname{span}_{E_p}\{\sqrt{2\pi\sqrt3}\,c:c\in\mathcal C\}.
\end{equation}

This contradicts \eqref{eq:fixed}, since $[T_p(H_Q):T_p]=p$ by Section~\ref{sec:ct}. Thus $1/2$ is excluded. By Lemma~\ref{lem:real} and Theorem~\ref{thm:positive} the only other candidates among positive rationals are $1$ and $2$. Proposition~\ref{prop:two} excludes $2$ and \eqref{eq:BM} proves the assertion for $1$. \qed

\section*{Author contributions and use of AI tools}
The author chose the problem, proposed the five-term relation, directed the work and suggested varying the coefficient of the first square. Anthropic's Claude assisted with the preliminary study of the half coefficient, including the calculation at $q=1$ and the original draft. OpenAI's ChatGPT assisted with review and writing and developed the arguments for unrestricted products, the radial and tangential estimates, the nonvanishing proofs and the application of the cyclic dilogarithm regulator.


\begin{thebibliography}{99}

\bibitem{CGZ}
F.~Calegari, S.~Garoufalidis and D.~Zagier,
\emph{Bloch groups, algebraic $K$-theory, units, and Nahm's conjecture},
Ann. Sci. \'Ec. Norm. Sup\'er. (4) \textbf{56} (2023), 383--426.

\bibitem{GZ}
S.~Garoufalidis and D.~Zagier,
\emph{Asymptotics of Nahm sums at roots of unity},
Ramanujan J. \textbf{55} (2021), 219--238.

\bibitem{HLSS}
L.~Han, Y.~Li, D.~Sauzin and S.~Sun,
\emph{Resurgence and partial theta series},
Funct. Anal. Appl. \textbf{57} (2023), 248--265.

\bibitem{JSM}
C.~Jennings-Shaffer and A.~Milas,
\emph{On $q$-series identities for false theta series},
Adv. Math. \textbf{375} (2020), Paper No.~107411.

\bibitem{JSM2}
C.~Jennings-Shaffer and A.~Milas,
\emph{Further $q$-series identities and conjectures relating false theta functions and characters},
in: Lie Groups, Number Theory, and Vertex Algebras, Contemp. Math. \textbf{768}, Amer. Math. Soc., Providence, RI, 2021, 253--269.

\bibitem{KMR}
S.~Kanade, A.~Milas and M.~C.~Russell,
\emph{On certain identities involving Nahm-type sums with double poles},
Adv. Appl. Math. \textbf{143} (2023), Paper No.~102452.

\bibitem{Zag}
D.~Zagier, \emph{Polylogarithms, Dedekind zeta functions, and the algebraic $K$-theory of fields}, in: Arithmetic Algebraic Geometry (Texel, 1989), Progr. Math. \textbf{89}, Birkh\"auser, Boston, 1991, 391--430.
\end{thebibliography}
\end{document}